\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[a4paper,margin=29mm,top=25mm,bottom=27mm]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{13506A}
\usepackage[unicode,colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Yuxuan Du},
  pdftitle={A candidate counterexample to the finiteness conjecture for rational matrices},
  pdfsubject={Joint spectral radius},
  pdfkeywords={finiteness property, joint spectral radius, rational matrices, matrix products}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb{Q}}

\newcommand{\DD}{\mathcal{D}}
\newcommand{\II}{\mathcal{I}}
\newcommand{\HH}{\widehat{\rho}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\sg}{\{+1,-1\}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\zm}[1]{[z^{#1}]}
\newcommand{\bstr}[1]{\text{\texttt{#1}}}
\newcommand{\Fsum}{\sum_{k}\sum_{\xi\in Z_k}}
\newcommand{\hrefdoi}[2]{\href{https://doi.org/#1}{#2}}

\title{A candidate counterexample to\\the finiteness conjecture for rational matrices}
\author{Yuxuan Du}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We propose a pair of strictly positive rational matrices with joint spectral
radius one for which every nonempty finite product has spectral radius
strictly less than one. The construction starts from an identity that
halves the length of certain binary words while squaring a complex
parameter. A tensor product indexed by roots of unity preserves this identity and
isolates terms of degrees four, six and eight that count local defects.
For arbitrary words we bound the error in the expansion by the number
of cuts needed to obtain foldable pieces, rather than by the length of
the word. This gives a strict bound by induction, while iterated folding
gives a sequence of products whose spectral radii tend to one. Symmetric
squares and a simultaneous change of basis over a cyclotomic field yield
a rational pair of order \(3^{33180}\). The finite coefficient checks
are specified in full.
\end{abstract}

\section{The rational finiteness problem}\label{sec:intro}

Write \(\rho(B)\) for the spectral radius of a square matrix \(B\).
For a pair \(\mathcal A=\{A_+,A_-\}\) of the same order and a nonempty
word \(u=u_0\cdots u_{L-1}\) on \(\sg\), let
\(A_u=A_{u_0}\cdots A_{u_{L-1}}\). The joint spectral radius
\cite{RS} is
\[
  \HH(\mathcal A)=
  \lim_{L\to\infty}\max_{|u|=L}\|A_u\|^{1/L}.
\]
The limit exists by submultiplicativity and is independent of the
choice of operator norm. The \emph{finiteness property} asks that
\(\HH(\mathcal A)=\rho(A_u)^{1/|u|}\) for at least one such \(u\).
The same definitions apply to any finite alphabet.

Lagarias and Wang \cite{LW} conjectured this property for every finite
set of real matrices. Bousch and Mairesse \cite{BM} disproved the real
conjecture. Hare, Morris, Sidorov and Theys \cite{HMST} gave an explicit
real counterexample and distinguished the rational question in
Section~9, Question~3 of their preprint. Jungers and Blondel \cite{JB}
proved that universal finiteness for nonnegative rational matrices is
equivalent to universal finiteness for pairs of binary matrices. Here a
binary matrix has entries in \(\{0,1\}\).

\begin{theorem}\label{thm:main}
There are two matrices \(A_+,A_-\) of order \(3^{33180}\), all of whose
entries are strictly positive rational numbers, such that
\begin{equation}\label{eq:main}
  \HH(\{A_+,A_-\})=1,\qquad
  \rho(A_u)<1\quad\text{for every nonempty finite word }u .
\end{equation}
In fact there are words \(u_m\) of lengths \(2^{m+1}\) for which
\(\rho(A_{u_m})\to1\).
\end{theorem}

\begin{corollary}\label{cor:binary}
Some pair of binary matrices fails to have the finiteness property.
\end{corollary}
\begin{proof}
Apply the equivalence of Jungers and Blondel
\cite[Theorem~1 in the preprint]{JB} to Theorem~\ref{thm:main}.
\end{proof}

The normalization in \eqref{eq:main} is part of the construction:
dividing a rational pair by its joint spectral radius need not preserve
rationality. In particular, at the threshold one, the absence of a
finite product with spectral radius at least one does not imply strict
stability. This conclusion does not settle whether strict stability
\(\HH<1\) is decidable for rational input.

\paragraph{Plan of the proof.}
We first construct a real-valued function \(F(s,u)\) of a small positive
parameter and a cyclic word. It is a positive multiple of the logarithm
of the spectral radius of a tensor product. For an operation \(\DD\)
that doubles the length of an even word we obtain the exact relation
\[
   F(s,\DD(v))=F(s^2,v).
\]
A bound \(F(s,u)<0\) for every nonempty word would then be sharp, since
one could iterate the relation on a fixed seed and let the parameter
tend to zero. The difficulty is that words very close to a foldable
word may be arbitrarily long. A Taylor remainder of order
\(O(|u|s^9)\) cannot exclude a word with only one defective region.
Sections~\ref{sec:local}--\ref{sec:cuts} replace the length in this
bound by a count of local defects. Section~\ref{sec:strict} then proves
strict negativity by induction. Section~\ref{sec:descent} realizes the
result over \(\Q\) without taking an entrywise real part or introducing
extra spectra. All products are unrestricted.

\section{An exact folding identity}\label{sec:fold}

Let \(k\in\{\tfrac12,1,\tfrac32\}\) and put
\[
 b=1-k,\qquad c=b(1-2k)\in\{0,1\},\qquad X=1+cz^2.
\]
For \(|z|\le 10^{-2}\) define
\begin{equation}\label{eq:factor}
 P=\frac{X+\sqrt{X^2-4b^2z^2}}{2},\qquad
 p=\sqrt P,\qquad q=\frac{bz}{p},\qquad a^2=kz .
\end{equation}
The first two square roots take the value one at zero. Indeed
\(\lvert X^2-4b^2z^2-1\rvert<0.000301\), so the branches exist in
a neighborhood of the closed disk and \(|P-1|<0.001\). Either choice
of \(a\) at a fixed \(z\) is allowed; changing its sign simultaneously
conjugates both matrices below by \(\diag(1,-1)\).

Suppressing the subscript \(k\) when possible, set
\[
 B=\diag(p,q),\qquad J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},
 \qquad M_\sigma(z)=B+\sigma aJ,\qquad \sigma\in\sg .
\]
The identities
\begin{equation}\label{eq:invariants}
 p^2+q^2=X,\qquad pq=bz,\qquad
 \det M_\sigma=z,\qquad M_-=M_+^\top
\end{equation}
follow from \(P^2-XP+b^2z^2=0\). All transposes in this paper are
ordinary transposes, not conjugate transposes.

\begin{lemma}[Folding]\label{lem:fold}
For fixed \(k\) and \(0<|z|\le 10^{-2}\), there is a single invertible
complex matrix \(C\) such that, for every \(\delta,e\in\sg\),
\begin{equation}\label{eq:fold}
 C^{-1} M_+(z)M_\delta(z)M_-(z)M_e(z) C
       = M_\delta(z^2)M_e(z^2).
\end{equation}
\end{lemma}

\begin{proof}
Write primes for evaluation at \(z^2\), and set \(D=M_+BM_+^\top\).
Since \(UJU^\top=(\det U)J\) for every two-by-two matrix \(U\),
\[
   M_+M_\delta M_-=D+\delta azJ .
\]
Using \eqref{eq:invariants}, we find
\begin{align*}
  \tr(DB)&=p^4+q^4+2kzpq
   =X^2-2b(1-2k)z^2=1+cz^4,\\
  \det(DB)&=b^2z^4 .
\end{align*}
The trace calculation uses \(c^2=c\). Thus \(DB\) has eigenvalues
\(p'^2\) and \(q'^2\), which are distinct by the bounds on \(P\).

Suppose first that \(b\ne0\). The matrix \(DB\) is self-adjoint for
the nondegenerate symmetric bilinear form with matrix \(B\), since
\((DB)^\top B=B(DB)\). Its two eigenvectors are \(B\)-orthogonal.
Neither is isotropic: otherwise it would be orthogonal to a basis.
Rescale these vectors, in the stated eigenvalue order, to have
\(B\)-squares \(p'\) and \(q'\), and take them as the columns of \(C\).
Then
\[
 C^\top B C=B',\qquad C^{-1}(DB)C=B'^2 .
\]
Multiplying the second equality on the right by \(B'^{-1}\) gives
\(C^{-1}DC^{-\top}=B'\). The determinant of the first gives
\((\det C)^2=z\). Change the sign of one column if necessary to have
\(\det C=a'/a\).

If \(b=0\), then \(p=1,\ q=0\). In this case
\[
 C=\begin{pmatrix}1&0\\a&a'/a\end{pmatrix}
 \quad\text{satisfies}\quad C^\top BC=B',\quad
 C^{-1}DC^{-\top}=B',\quad \det C=a'/a
\]
directly. In either case insert \(C^{-\top}C^\top\) between the two
factors \(D+\delta azJ\) and \(B+eaJ\). The factors after congruence
are \(B'+\delta(az/\det C)J\) and \(B'+e(a\det C)J\), respectively.
Both scalar coefficients without their signs equal \(a'\), proving
\eqref{eq:fold}.
\end{proof}

For an even word \(v=\delta_1e_1\cdots\delta_re_r\) define
\begin{equation}\label{eq:D}
 \DD(v)=(+\,\delta_1\,-\,e_1)\cdots(+\,\delta_r\,-\,e_r).
\end{equation}
The same \(C\) works in every block, so \(M_{\DD(v)}(z)\) is similar
to \(M_v(z^2)\). Cyclic shifts preserve spectral radius. In what
follows a cyclic word is a finite word read periodically, with an
arbitrary choice of starting position.

\section{Filtering with roots of unity}\label{sec:filter}

The filter has two requirements. It must assign signs to Taylor
coefficients without placing negative multiplicities in a tensor
product, and it must be invariant under squaring so that folding
survives. The following choice meets both requirements.

Put \(H=105\), \((w_{1/2},w_1,w_{3/2})=(4,-5,2)\). Let \(\mu_m\)
denote the multiset of all \(m\)-th roots of unity, each occurring
once. Start, for each \(k\), with the formal signed multiset
\begin{equation}\label{eq:filter}
 H w_k\mu_1-\frac{2H w_k}{3}\mu_3
         -\frac{H w_k}{5}\mu_5-\frac{H w_k}{7}\mu_7 .
\end{equation}
In each summand separately, without cancellation, replace every copy
of \(-\{\xi\}\) by the ten elements
\(\{\xi\eta:\eta\in\mu_{11},\ \eta\ne1\}\). Write \(Z_k\) for the
resulting ordinary multiset. For example, when \(k=\tfrac12\), the
first summand gives \(420\) copies of \(1\); the three remaining
summands respectively give \(8400,4200,4200\) roots. Altogether
\[
  (|Z_{1/2}|,|Z_1|,|Z_{3/2}|)=(17220,7350,8610),
  \qquad \sum_k |Z_k|=33180 .
\]
Each \(Z_k\) is permuted by squaring and by every automorphism of
\(\Q(\zeta_{1155})/\Q\), where \(\zeta_{1155}\) is a primitive
\(1155\)-th root and \(1155=3\cdot5\cdot7\cdot11\).
Indeed every set of roots used here has odd order, and an automorphism
raises roots to a power coprime to \(1155\).

For \(1\le j\le8\), the replacement has the same \(j\)-th power sum
as the negative copy, since
\(\sum_{\eta\in\mu_{11}\setminus\{1\}}\eta^j=-1\). Applying
\(\sum_{\xi\in\mu_m}\xi^j=m\ind_{\{m\mid j\}}\) to
\eqref{eq:filter} gives
\begin{equation}\label{eq:moments}
 \frac1H\sum_{\xi\in Z_k}\xi^j=w_k
 \begin{cases}
  1,& j=1,2,4,8,\\
  -1,& j=3,6,\\
  0,& j=5,7 .
 \end{cases}
\end{equation}
This moment assertion is needed only up to degree eight. Invariance
of the multisets under squaring, in contrast, is exact.

For \(0<s\le10^{-2}\) define
\begin{equation}\label{eq:F}
 F(s,u)=\frac1H\Fsum\log\rho\big(M_{k,u}(s\xi)\big),
 \qquad T_\sigma(s)=\bigotimes_{k,\ \xi\in Z_k}M_{k,\sigma}(s\xi).
\end{equation}
Here \(M_{k,u}\) is the word product at fixed \(k\), and all sums
and tensor products count multiplicities. Each factor in a tensor
product reads the \emph{same} word, so that
\(\log\rho(T_u(s))=H F(s,u)\). This uses only the fact that the
eigenvalues of a tensor product are the pairwise products of the
eigenvalues of its factors, as one sees by triangularization. By
Lemma~\ref{lem:fold} and the permutation \(\xi\mapsto\xi^2\),
\begin{equation}\label{eq:foldF}
 \boxed{F(s,\DD(v))=F(s^2,v)}\qquad (|v|\text{ even}).
\end{equation}

\section{Local expansions with a uniform bound}\label{sec:local}

Take a nonempty cyclic word \(u\) of length \(L\), with indices
understood modulo \(L\), and write \(x_i=u_i u_{i+1}\). For one
factor at a time let \(t=z/P\) and consider the periodic equations
\begin{equation}\label{eq:r}
 r_i=1+\frac{t x_i r_{i+1}}{1-k t x_i r_{i+1}} .
\end{equation}

\begin{lemma}\label{lem:local}
For \(|z|\le10^{-2}\) there is a unique solution of \eqref{eq:r}
with all \(|r_i|\le2\). Its coordinates are holomorphic in the open
disk and continuous on the closed disk. Set
\begin{equation}\label{eq:local-log}
 \ell_{k,i}(z,u)=\tfrac12\log P+\log(1-k t x_i r_{i+1}),
\end{equation}
taking both logarithms to vanish at zero. Then
\[
 \log\rho(M_{k,u}(z))=\Re\sum_{i=0}^{L-1}\ell_{k,i}(z,u).
\]
For \(j\ge1\), the coefficient \(\zm{j}\ell_{k,i}(z,u)\) is a
rational number
\(h_{k,j}(x_i,\ldots,x_{i+j-1})\) that depends only on the indicated
\(j\) signs. Its absolute value is at most \(100^j\), independently
of \(L\).
\end{lemma}

\begin{proof}
We have \(|t|<0.011\). On the disk \(|r|\le2\) the denominator
on the right of \eqref{eq:r} has modulus at least \(1-0.033\).
Consequently the right side has modulus at most
\(1+0.022/(1-0.033)<2\), and its derivative in \(r_{i+1}\) has
modulus at most \(0.011/(1-0.033)^2<0.013\). The simultaneous
iteration starting at \(r_i=1\) is thus a contraction in the maximum
norm, uniformly over the disk and over all word lengths. Uniform
convergence gives the asserted regularity.

For the column vectors \(v_i=(1,u_i(a/p)r_i)^\top\), multiplication
using \(b+k=1\) gives
\[
 M_{u_i}v_{i+1}=p(1-k t x_i r_{i+1})v_i .
\]
Periodicity supplies an eigenvalue equal to the product of these
scalars. Each has modulus greater than \(0.9\), whereas the
determinant of the product is \(z^L\). The other eigenvalue has
modulus at most \((|z|/0.9)^L\), strictly smaller. Thus
\eqref{eq:local-log} sums to an analytic logarithm of a dominant
eigenvalue. Taking its real part, rather than treating the spectral
radius as a holomorphic function, gives the formula.

Each substitution in \eqref{eq:r} carries a factor \(t=O(z)\) on
the dependence on the next coordinate. More precisely, replacing
the argument by one congruent modulo \(z^m\) changes the right side
by \(O(z^{m+1})\); this holds also for the second logarithm in
\eqref{eq:local-log}. One may therefore replace \(r_{i+j}\) by \(1\)
to compute the coefficient of degree \(j\), since \(r_{i+j}=1+O(z)\).
This proves locality even when a window wraps around the word several
times. The defining Taylor recursions have rational coefficients.
Finally \(|P-1|<0.001\), \(|k t x_i r_{i+1}|\le0.033\), and
\(|\log(1+w)|\le-\log(1-|w|)\) show that
\(|\ell_{k,i}|<1\). The coefficient bound follows from Cauchy's
estimate.
\end{proof}

For \(0<s<10^{-2}\) write
\begin{equation}\label{eq:series}
 F(s,u)=\sum_{j\ge1} f_j(u)s^j,\qquad
 f_j(u)=\sum_{i=0}^{L-1}\psi_j(u_i,\ldots,u_{i+j}).
\end{equation}
Indeed \(\psi_j\) is the real part of the weighted sum of
\(\xi^j h_{k,j}(x_i,\ldots,x_{i+j-1})\) over the factors in
\eqref{eq:F}, divided by \(H\). In particular we have the uniform
bound on individual windows
\begin{equation}\label{eq:psibound}
    |\psi_j|\le \frac{33180}{H}\,100^j=316\cdot100^j.
\end{equation}
Equation~\eqref{eq:series} also defines \(F(0,u)=0\) by continuity.

\section{A finite certificate through degree eight}\label{sec:cert}

Define
\[
 W_j(x_1,\ldots,x_j)=\sum_k w_k\,h_{k,j}(x_1,\ldots,x_j).
\]
By \eqref{eq:moments} the first eight local coefficient functions
in \eqref{eq:series}, written in bond signs \(x_i\), are respectively
\begin{equation}\label{eq:8list}
 W_1,\ W_2,\ -W_3,\ W_4,\ 0,\ -W_6,\ 0,\ W_8 .
\end{equation}
We will use the following defect bits and cyclic counts:
\begin{align}
 d_i&=\ind_{\{u_i=u_{i+2}\}}=\tfrac12(1+x_i x_{i+1}),
 & N_\ell&=\sum_i d_i d_{i+\ell}\qquad(\ell=1,3,5),\label{eq:defects}\\
 N_0&=\#\{i:d_i\cdots d_{i+5}=\bstr{000000}\},
 &N_a&=\#\{i:d_i\cdots d_{i+5}=\bstr{101010}\}.\notag
\end{align}
In particular \(N_0\) is a count of six zero bits, not a lag-zero
correlation. All counts are with overlaps, and a window may be longer
than the word. Let
\begin{equation}\label{eq:budget}
 B_*(u)=N_1+N_3+N_5+N_0+N_a.
\end{equation}

\begin{proposition}[Coefficient bounds]\label{prop:coeff}
For every cyclic word,
\begin{align}
 f_1=f_2=f_3=f_5=f_7&=0,\qquad f_4=-4N_1,\label{eq:low}\\
 f_6&\le -4N_3+10^5N_1,\label{eq:six}\\
 f_8&\le -(N_5+N_0+N_a)+10^5(N_1+N_3).\label{eq:eight}
\end{align}
\end{proposition}

For even \(j\), simultaneous sign reversal of all arguments leaves
\(W_j\) invariant. In fact \(P\) is even in \(z\), and changing
\(z\) to \(-z\) changes \(t\) to \(-t\), which is equivalent to
negating all the \(x\)'s. Hence a \((j-1)\)-bit string
\(d=d_0\cdots d_{j-2}\) determines the value
\[
 E_j(d)=W_j(x_1,\ldots,x_j),\qquad
 x_1=1,\qquad x_{i+2}=(2d_i-1)x_{i+1}\quad(0\le i\le j-2).
\]
A \emph{conflict at distance \(\ell\)} inside a window means that two
bits of that window, \(\ell\) positions apart, are both one. This
test does not wrap around the ends of the window itself.

For functions \(g_j\) on strings of length \(j-2\), write
\[
  \Delta g_j(d)=g_j(d_1\cdots d_{j-2})-g_j(d_0\cdots d_{j-3}).
\]
The point of these differences is that they sum to zero over the
windows of a cyclic word. Table~\ref{tab:g} specifies the three
functions used below.

\begin{table}[htbp]
\centering\small
\caption{Potentials multiplied by eight. Entries not shown are zero.}
\label{tab:g}
\begin{tabular}{@{}cr@{\qquad}cr@{\qquad}cr@{\qquad}cr@{}}
\toprule
\(d\)&\(8g_4\)&\(d\)&\(8g_6\)&\(d\)&\(8g_8\)&\(d\)&\(8g_8\)\\
\midrule
\texttt{00}&0&\texttt{0000}&8&\texttt{000000}&8&\texttt{010001}&22\\
\texttt{01}&0&\texttt{0001}&8&\texttt{000001}&8&\texttt{010100}&30\\
\texttt{10}&8&\texttt{0010}&0&\texttt{000010}&0&\texttt{010101}&30\\
\texttt{11}&8&\texttt{0100}&0&\texttt{000100}&0&\texttt{100000}&169\\
&&\texttt{0101}&0&\texttt{000101}&0&\texttt{100001}&169\\
&&\texttt{1000}&34&\texttt{001000}&30&\texttt{100010}&161\\
&&\texttt{1001}&34&\texttt{001010}&22&\texttt{101000}&291\\
&&\texttt{1010}&42&\texttt{010000}&22&\texttt{101010}&299\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[Window identities]\label{lem:windows}
We have \(W_1=W_2=0\) and \(W_3=(x_1-x_2)/2\).
For a window of length \(j-1\), the entries of Table~\ref{tab:g}
give the following:
\begin{align}
 E_4(d)&=\Delta g_4(d)-4d_0d_1
   &&\text{on every three-bit window},\label{eq:w4}\\
 E_6(d)&=\Delta g_6(d)+4d_0d_3
   &&\text{if there is no distance-one conflict}.\label{eq:w6}
\end{align}
On seven-bit windows with no conflict at distance one or three,
\begin{equation}\label{eq:w8}
 E_8(d)\le\Delta g_8(d)-d_0d_5
     -\ind_{\{d_0\cdots d_5\in\{\bstr{000000},\bstr{101010}\}\}} .
\end{equation}
Over \emph{all} windows, including those excluded by the conditions,
the maxima of \(|E_4|,|E_6|,|E_8|\) are \(4,148,3546\), respectively.
\end{lemma}

\begin{proof}
We give a finite rational calculation, including the intermediate
values on every window where a comparison is needed. Work in
\(\Q[z]/(z^9)\). For each \(k\), initialize \(P_0=1\) and set
\begin{equation}\label{eq:iterp}
 P_{r+1}=1+cz^2-b^2z^2/P_r\quad(0\le r<5),\qquad
 P=P_5,\qquad t=z/P .
\end{equation}
This recovers \eqref{eq:factor} in the truncated ring, since each
iteration increases the order of agreement by at least two. For sign
strings set \(R(\varnothing)=1\), and, in increasing order of length,
for \(x=\eps y\) with first sign \(\eps\) put
\begin{equation}\label{eq:rec}
 h=t\eps R(y),\qquad R(x)=1+\frac{h}{1-kh},\qquad
 h_{k,|x|}(x)=\zm{|x|}\big(\tfrac12\log P+\log(1-kh)\big).
\end{equation}
Lemma~\ref{lem:local} justifies the terminal value \(1\). For
\(U=\sum U_i z^i\) with \(U_0=1\), the coefficients of
\(V=\log U\) used here are
\begin{equation}\label{eq:log}
 V_0=0,\qquad
 V_i=U_i-\sum_{r=1}^{i-1}\frac{r}{i}V_r U_{i-r}.
\end{equation}
This follows from \(UV'=U'\).

For degrees one to three, evaluating \eqref{eq:rec} on the
\(2+4+8\) sign strings and combining with weights \(4,-5,2\)
gives zero in degrees one and two; in degree three the values in the
order \texttt{+++, ++-, +-+, +--, -++, -+-, --+, ---} are
\(0,0,1,1,-1,-1,0,0\). For each \(j=4,6,8\), enumerate the bit
strings of length \(j-1\) in lexicographic order, reconstruct the
sign string starting with \(x_1=1\), and compute \(E_j\) using
\eqref{eq:rec}. Take the maximum absolute value before filtering out
conflicts. The results are
\[
 \begin{array}{c|rrr}
 j & \text{all windows} & \text{retained windows} & \max|E_j|\\ \hline
 4 &   8 &  8 & 4\\
 6 &  32 & 13 & 148\\
 8 & 128 & 25 & 3546
 \end{array}
\]
where retention means that the conditions in
\eqref{eq:w4}--\eqref{eq:w8} hold. The lists of \(8E_j\) on
the retained windows, still in lexicographic order, are
\begin{align*}
 j=4:\quad &0,0,8,8,-8,-8,-32,-32;\\
 j=6:\quad &0,0,-8,0,0,34,34,42,-26,-26,-2,-42,-42;\\
 j=8:\quad &-16,-16,-8,0,0,30,22,-8,-8,8,8,147,147,\\
           &139,261,269,-161,-161,-185,-161,-161,-269,-269,-301,-301.
\end{align*}
Subtracting from the corresponding right sides in
\eqref{eq:w4}--\eqref{eq:w8}, also multiplied by eight, gives zero
except in degree eight. There the nonzero differences are \(8\)
on \(\bstr{0000000},\allowbreak\bstr{0000001},\allowbreak\bstr{1000010}\), and \(24\)
on \(\bstr{1010100},\bstr{1010101}\). For example, on
\(\bstr{1010100}\) the scaled right side is
\(30-299-8=-277\), while the scaled left side is \(-301\).
This proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:coeff}]
The degree-three term is a cyclic difference, and the other zero
coefficients follow from \eqref{eq:8list} and Lemma~\ref{lem:windows}.
Summing \eqref{eq:w4} gives \(f_4=-4N_1\).

A given distance-one conflict can spoil at most four five-bit windows:
there are four possible offsets of its first bit. This bound counts
occurrences, and so is valid for short cyclic words as well. On an
excluded window the absolute discrepancy in \eqref{eq:w6} is at most
\(148+2(42/8)+4<163\). Since \(f_6\) uses \emph{minus} \(E_6\),
cyclic summation yields \(f_6\le-4N_3+4\cdot163N_1\).
Similarly there are at most \(6N_1+4N_3\) excluded seven-bit windows.
On each, the excess of \(E_8\) over the right side of
\eqref{eq:w8} is at most \(3546+2(299/8)+2<3700\). Summing and
rounding the two error bounds upwards proves
\eqref{eq:six} and \eqref{eq:eight}.
\end{proof}

\section{Cutting words and controlling the remainder}\label{sec:cuts}

A word of the form \(\DD(v)\) has an alternating sequence of fixed
signs in one parity class, while its other parity class carries the
letters of \(v\). The bits \(d_i\) detect where this alternation
fails. We first locate the changes of parity, then estimate how much
they cost in \eqref{eq:series}.

\begin{lemma}[Cutting]\label{lem:cuts}
If \(B_*(u)=0\), a cyclic shift of \(u\) is \(\DD(v)\) for a
nonempty even word \(v\). If \(B_*(u)>0\), one can retain disjoint
nonempty consecutive pieces \(u_j=\DD(v_j)\) of the cyclic word,
possibly none, such that
\begin{equation}\label{eq:cuts}
 \#\{\text{pieces}\}\le B_*(u),\qquad
 |u|-\sum_j |u_j|\le8B_*(u),\qquad
 \sum_j N_1(v_j)\le5B_*(u).
\end{equation}
The last count treats each \(v_j\) as its own cyclic word.
\end{lemma}

\begin{proof}
Abbreviate \(B_*(u)\) to \(B_*\). If no bit \(d_i\) is one,
then \(N_0=|u|\) and we discard the entire word. Otherwise list the
positions of the ones in cyclic order, measuring each gap as the
forward distance from one position to the next. For a single one the
gap is \(|u|\).

A gap of length \(1,3\) or \(5\) contributes to \(N_1,N_3\) or
\(N_5\), respectively, at its initial position. An odd gap of length
at least seven contains a run of at least six zeros, contributing
to \(N_0\). These charges are distinct for different gaps. Hence
there are at most \(B_*\) odd gaps.

If there are no odd gaps, the word has even length and all ones have
the same parity. In the other parity class \(u_{i+2}=-u_i\) at every
step. Returning to the starting sign therefore takes an even number
of steps of length two, so \(4\mid |u|\). Starting at a plus sign
in this class gives precisely a word \(\DD(v)\). This proves the
assertion when \(B_*=0\), and if \(B_*>0\) we may retain the entire
word as one piece in this case.

\pagebreak[3]
Otherwise cut immediately before the terminal one of each odd gap,
using the same indices in \(u\) and \(d\). Each resulting interval
contains ones of only one parity, counted from its left endpoint.
Signs in the opposite parity class alternate wherever two consecutive
members of that class lie in the interval. In an interval with at least
four letters, the first four therefore include a plus in that class.
Discard at most three initial letters to start there, and then at most
three final letters to make the length a multiple of four. Discard
shorter intervals outright and ignore empty remainders. Every surviving
piece is \(\DD(v_j)\). There were at most \(B_*\) intervals, so the
first two bounds of \eqref{eq:cuts} follow.

For the last bound, a contribution to \(N_1(v_j)\) is a block
\(\alpha\beta\alpha\beta\) of four consecutive letters of \(v_j\).
Exclude at most the last four possible starting positions of each
\(v_j\), so the block and one further coarse letter fit without
wrapping. In \(u_j\) the four letters occupy positions
\(i,i+2,i+4,i+6\). Positions \(i+1,i+3,i+5,i+7\) carry alternating
fixed signs, including the sign after the last of the four letters.
For some \(\tau\in\sg\), the relevant letters and bits are
\[
 \begin{array}{c|cccccccc}
 \text{offset from }i&0&1&2&3&4&5&6&7\\ \hline
 u&\alpha&\tau&\beta&-\tau&\alpha&\tau&\beta&-\tau\\
 d&\ind_{\{\alpha=\beta\}}&0&\ind_{\{\alpha=\beta\}}&0&
        \ind_{\{\alpha=\beta\}}&0&&
 \end{array}
\]
Thus the original six-bit window \(d_i\cdots d_{i+5}\) is
\(\bstr{101010}\) if \(\alpha=\beta\), and \(\bstr{000000}\)
otherwise. Distinct retained starts give distinct original positions,
so \(\sum_j N_1(v_j)\le N_a+N_0+4B_*\le5B_*\).
\end{proof}

Define the Taylor remainder
\[
 R_m(s,u)=F(s,u)-\sum_{i=1}^{m}f_i(u)s^i .
\]
The following estimate compares two different scales. Its right side
does not grow with the lengths of the retained pieces.

\begin{lemma}[Remainder per cut]\label{lem:remainder}
For \(B_*(u)>0\), choose pieces as in Lemma~\ref{lem:cuts}. Then,
for \(0<s\le10^{-4}\),
\begin{equation}\label{eq:remainder}
 \left|R_8(s,u)-\sum_j R_4(s^2,v_j)\right|
        \le 10^{24} B_*(u)s^9 .
\end{equation}
\end{lemma}

\begin{proof}
Compare the coefficient \(f_n(u)\) with \(\sum_j f_n(u_j)\),
reading each retained piece cyclically. By \eqref{eq:series}, a start
that is retained and has at least \(n\) further letters in the same
piece contributes exactly the same term on both sides. At most
\(8B_*\) starts are discarded. At most \(n\) starts per piece are
retained but can have a changed window, in which case we bound both
the old and the new term. These bounds remain valid for a piece
shorter than \(n+1\). By \eqref{eq:psibound},
\begin{equation}\label{eq:perdegree}
 \left|f_n(u)-\sum_j f_n(u_j)\right|
   \le 316(8+2n)100^n B_* .
\end{equation}
For \(q_0=100s\le0.01\) the sum of the scalar bounds for \(n\ge9\),
after multiplication by \(s^n\), is
\[
 316\,q_0^9
 \left(\frac{26}{1-q_0}+\frac{2q_0}{(1-q_0)^2}\right)
 <10^{24}s^9 .
\]
Finally \eqref{eq:foldF} holds as a power series at zero by
\eqref{eq:series}. Its odd coefficients vanish for a folded word and
its degree-\(2n\) coefficient is the degree-\(n\) coefficient of
the shorter word. Hence \(R_8(s,u_j)=R_4(s^2,v_j)\), proving
\eqref{eq:remainder}.
\end{proof}

\section{Strict bounds for all finite words}\label{sec:strict}

The induction needs more than strict negativity. The fourth-order term
in the shorter words has already been counted through order eight in
the original one, so it must be subtracted before the remainder can be
estimated.

\begin{proposition}\label{prop:strict}
For every nonempty cyclic word \(u\) and every \(0<s\le10^{-40}\),
\begin{equation}\label{eq:strict}
   F(s,u)<0,\qquad F(s,u)\le(-4+s)s^4 N_1(u).
\end{equation}
\end{proposition}

\begin{proof}
We prove both assertions by induction on length, simultaneously for
the stated range of \(s\). If \(B_*(u)=0\), then \(N_1(u)=0\).
By Lemma~\ref{lem:cuts} and \eqref{eq:foldF}, \(F(s,u)=F(s^2,v)\)
for a word of half the length. Strict negativity for this shorter
word gives both claims.

Suppose \(B_*(u)>0\). Choose pieces \(\DD(v_j)\) as in
Lemma~\ref{lem:cuts}. Each \(v_j\) is shorter than \(u\), so the
inductive bound at \(s^2\), together with \eqref{eq:low}, gives
\[
 R_4(s^2,v_j)=F(s^2,v_j)+4s^8 N_1(v_j)
       \le s^{10}N_1(v_j).
\]
For an empty family the sum of these bounds is zero. In particular
this argument requires no inductive assertion at length one, where
there can be no nonempty retained piece.

Combining Proposition~\ref{prop:coeff}, \eqref{eq:cuts} and
\eqref{eq:remainder} yields
\begin{align*}
 F(s,u)\le{}&
   -4s^4N_1-4s^6N_3-s^8(N_5+N_0+N_a)\\
   &+10^5\big(s^6N_1+s^8(N_1+N_3)\big)
    +(10^{24}s^9+5s^{10})B_* .
\end{align*}
Here \(10^{24}s^9+5s^{10}<\tfrac12s^8\). Also
\(10^5(s^6+s^8)+\tfrac12s^8<s^5\) and
\((10^5+\tfrac12)s^8<s^6\) on our parameter interval. We obtain
\[
 F(s,u)\le(-4+s)s^4N_1-3s^6N_3
              -\tfrac12s^8(N_5+N_0+N_a).
\]
At least one count is positive because \(B_*(u)>0\). This proves
\eqref{eq:strict}, including the initial case.
\end{proof}

For the matching lower estimate let \(u_m=\DD^m(++)\), with
\(\DD^0\) the identity. For a fixed \(s\) in the preceding range,
\begin{equation}\label{eq:approach}
 |u_m|=2^{m+1},\qquad
 F(s,u_m)=F(s^{2^m},++)\longrightarrow0.
\end{equation}
The limit on the right uses continuity at zero for a \emph{fixed}
two-letter word. Thus long products can have spectral radius close to
one even before taking roots of order equal to the word length.

\section{A strictly positive rational realization}\label{sec:descent}

The entries in \eqref{eq:factor} contain radicals, and the matrices in
\eqref{eq:F} are complex. We remove the radicals before descending to
\(\Q\). It is important that both changes of coordinates work for the
two letters at once and that the final basis is independent of the
small parameter.

\subsection{Removing radicals by symmetric squares}

Write \(s=\lambda^2\) and \(z=\lambda^2\xi\), with
\(0<\lambda\le10^{-20}\). On the three-dimensional complex space
of symmetric two-by-two matrices consider the map
\[
      Y\longmapsto M_\sigma(z)Y M_\sigma(z)^\top .
\]
Products of these maps act by the corresponding word products.
If a two-by-two matrix has eigenvalues \(\alpha,\beta\), the three
eigenvalues of its action are \(\alpha^2,\alpha\beta,\beta^2\), by
triangularizing the matrix and using the induced basis. Thus the
spectral radius of every word is squared.

Let \(m=(p+q)/2\), \(n=(p-q)/2\). For each factor use the basis
\begin{equation}\label{eq:basis}
 I,\qquad mn\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 \frac{an}{\lambda}\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\end{equation}
These vectors form a basis: \(a\ne0\), and the bounds on \(p,q\)
imply \(p\ne\pm q\). This basis depends on \(k,\xi,\lambda\), but
not on \(\sigma\). Multiplying out the images of the three basis
vectors gives the matrix
\begin{equation}\label{eq:U}
 U_{k,\xi,\sigma}(\lambda)=
 \begin{pmatrix}
 m^2+n^2+a^2& 2m^2n^2&-2\sigma a^2n^2/\lambda\\
 2&m^2+n^2-a^2&-2\sigma a^2/\lambda\\
 2\sigma\lambda&2\sigma m^2\lambda&pq-a^2
 \end{pmatrix}.
\end{equation}
The identities
\[
  m^2=\frac{X+2bz}{4},\qquad n^2=\frac{X-2bz}{4},\qquad
  pq=bz,\qquad a^2=kz
\]
show that \eqref{eq:U} has entries in \(\Q(\xi)[\lambda]\):
the apparent denominator \(\lambda\) divides \(a^2=k\lambda^2\xi\).
In particular, although the basis \eqref{eq:basis} was used only for
positive \(\lambda\), we may evaluate the polynomial matrix at zero.
For every label and either sign the result is the same:
\begin{equation}\label{eq:Uzero}
 U_0=\begin{pmatrix}1/2&1/8&0\\2&1/2&0\\0&0&0\end{pmatrix},
 \qquad U_0^2=U_0,\qquad \operatorname{rank}U_0=1 .
\end{equation}

\subsection{A simultaneous rational form}

Let \(\II\) be the set of the \(33180\) labelled copies of \((k,\xi)\)
in \eqref{eq:F}. We distinguish identical roots by retaining their
source summand in \eqref{eq:filter}, the copy number in its absolute
multiplicity and, for a replacement, the two root labels before
multiplication. Thus \(G=\Gal(K/\Q)\), where
\(K=\Q(\zeta_{1155})\), acts on \(\II\) by conjugating the root
labels and leaving the summand, \(k\) and copy number unchanged.
Define
\begin{equation}\label{eq:V}
 V_\sigma(\lambda)=
       \bigotimes_{(k,\xi)\in\II}U_{k,\xi,\sigma}(\lambda).
\end{equation}
Its order is \(D_0=3^{33180}\). By the symmetric-square calculation,
for every nonempty \(u\) and \(0<\lambda\le10^{-20}\),
\begin{equation}\label{eq:spec}
 \log\rho(V_u(\lambda))=2H F(\lambda^2,u).
\end{equation}

\begin{lemma}\label{lem:desc}
There is an invertible matrix \(S\) over \(K\), independent of
\(\lambda\) and of \(\sigma\), such that
\(Q_\sigma(\lambda)=S^{-1}V_\sigma(\lambda)S\) has entries in
\(\Q[\lambda]\). Both \(Q_\sigma(0)\) are the same rank-one
idempotent.
\end{lemma}

\begin{proof}
Index the standard tensor basis by functions
\(f:\II\to\{1,2,3\}\). Give \(K^{D_0}\) the semilinear action
\[
    g(c e_f)=g(c)e_{gf},\qquad
    (gf)(i)=f(g^{-1}i),\qquad g\in G .
\]
Extend this action to polynomials by fixing \(\lambda\). Since
\(g(U_{k,\xi,\sigma})=U_{k,g\xi,\sigma}\) coefficientwise by
\eqref{eq:U}, the action commutes with both maps in \eqref{eq:V}.

For each orbit of the functions \(f\), fix a representative and let
\(D\le G\) be its stabilizer. Choose a \(\Q\)-basis
\(\beta_1,\ldots,\beta_{[G:D]}\) of the fixed field \(K^D\), and form
the vectors
\begin{equation}\label{eq:orbitbasis}
 b_{f,j}=\sum_{gD\in G/D}g(\beta_j)e_{gf}.
\end{equation}
Each term is independent of the choice of coset representative, and
each vector is fixed by the semilinear action. On this orbit their
coordinate matrix is the embedding matrix
\((g(\beta_j))_{gD,j}\). The restrictions of the coset representatives
to \(K^D\) are the distinct embeddings of \(K^D\) into \(K\).
The matrix is nonsingular: its determinant squared is the discriminant
of a basis of the separable extension \(K^D/\Q\).

Taking all orbits yields a \(K\)-basis of \(K^{D_0}\); let \(S\)
have these basis vectors as columns. As each \(V_\sigma\) commutes
with the action, the coefficients of every image of a basis vector
in this basis are fixed by \(G\). They lie in \(\Q[\lambda]\).
Finally \eqref{eq:Uzero} shows that \(V_\sigma(0)\) is the tensor
product of \(33180\) copies of \(U_0\), and therefore the same rank-one
idempotent for either \(\sigma\). Similarity gives the claim.
\end{proof}

This is a change of basis in the original tensor space, not a direct
sum over field embeddings. In particular \eqref{eq:spec} remains
an equality for every word.

\subsection{Positivity and the joint spectral radius}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Every rational rank-one idempotent is similar over \(\Q\) to every
other one of the same order: use bases of its image and kernel.
Consequently there is a fixed invertible rational matrix \(R\) such
that the two polynomial matrices
\[
   A_\sigma(\lambda)=R^{-1}Q_\sigma(\lambda)R
   \quad\text{satisfy}\quad
   A_\sigma(0)=D_0^{-1}\ind\ind^\top ,
\]
where \(\ind\) is the all-ones column of length \(D_0\).
Since there are finitely many entries and all are strictly positive
at zero, both matrices are strictly positive for all sufficiently
small positive \(\lambda\). Fix any rational such \(\lambda\) with
\(\lambda\le10^{-20}\) and write \(A_\sigma=A_\sigma(\lambda)\).
This choice can be made by testing \(\lambda=10^{-j}\) for
\(j=20,21,\ldots\) in order, using exact rational comparisons.
The dimension makes expansion impractical, but no bound on the time
needed to expand the pair is required.

By \eqref{eq:spec} and Proposition~\ref{prop:strict}, every nonempty
word has \(\rho(A_u)<1\). By \eqref{eq:approach} the products for
\(u_m=\DD^m(++)\) satisfy
\[
    \rho(A_{u_m})=\exp\!\left(2H F(\lambda^{2^{m+1}},++)\right)
        \longrightarrow 1 .
\]
Since the norm dominates the spectral radius, taking
\(2^{m+1}\)-st roots along this subsequence gives \(\HH\ge1\).

For completeness we prove the reverse inequality directly, without
needing the generalized spectral radius formula of Berger and Wang
\cite{BW}. Define
\[
 C_0=\max_{\sigma,i,j,h}\frac{(A_\sigma)_{ih}}{(A_\sigma)_{jh}}<\infty .
\]
The row sums of a nonempty product are the entries of \(A_\sigma y\),
where \(A_\sigma\) is its leftmost factor and \(y\) is the remaining
product applied to \(\ind\), or \(\ind\) itself. The largest row
sum is at most \(C_0\) times the smallest. If \(m_u\) is the smallest,
then \(A_u\ind\ge m_u\ind\) entrywise. Iterating and taking roots
gives \(\rho(A_u)\ge m_u\). It follows that
\[
   \|A_u\|_\infty\le C_0\,m_u\le C_0\,\rho(A_u)<C_0 .
\]
Taking the maximum at each length and then length roots gives
\(\HH\le1\). This proves \eqref{eq:main}.
\end{proof}

\clearpage
\appendix
\section{An alternative check of the local coefficients}\label{app:check}

The finite certificate can also be evaluated directly from matrix
products, without iterating the fractional transformation
\eqref{eq:r}. This gives a check on both the order of multiplication
and the endpoint convention in \eqref{eq:rec}. For \(z\ne0\), put
\(E=\diag(1,a/p)\). Then
\[
 L_\sigma=p^{-1}E^{-1}M_\sigma E
       =\begin{pmatrix}1&-\sigma kt\\ \sigma&bt\end{pmatrix}.
\]
This expression has a regular value at \(z=0\). For a finite sign
word \(v\), write \(\eta(v)=(L_v)_{11}\), whose constant term is one.
Given \(x_1,\ldots,x_j\), choose \(u_0=1\) and \(u_i=u_{i-1}x_i\).
Then
\begin{equation}\label{eq:alternative}
 h_{k,j}(x_1,\ldots,x_j)=\zm{j}
 \left(\tfrac12\log P+\log \eta(u_0\cdots u_j)
                    -\log \eta(u_1\cdots u_j)\right).
\end{equation}
Indeed \(L_{u_j}(1,0)^\top=(1,u_j)^\top\), which corresponds to
the terminal value \(r_j=1\). Multiplication from right to left
gives the projective coordinates \(u_i r_i\) and multiplies the first
coordinate by \(1-kt x_{i+1} r_{i+1}\) at position \(i\), with
indices here starting at zero for letters and one for bond signs.
The ratio of the two first coordinates in \eqref{eq:alternative}
retains just the factor at \(i=0\). Lemma~\ref{lem:local} proves the
formula.

For a direct exact check through degree eight, one may expand the
square root in \eqref{eq:factor} by the binomial series, use the
matrices \(L_\sigma\) in \(\Q[z]/(z^9)\), and compute the logarithms
by \(\log(1+q)=\sum_{r=1}^8(-1)^{r+1}q^r/r\) for \(q(0)=0\).
There are \(\sum_{j=1}^8 2^{j+1}=1020\) sign words per \(k\)
if both choices of initial sign are used. This check concerns local
coefficients only. The passage from bounded windows to all word
lengths is the content of Lemmas~\ref{lem:cuts}
and~\ref{lem:remainder} and Proposition~\ref{prop:strict}.

\end{document}